\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,array,tabularx,booktabs,microtype}
\usepackage[textwidth=159mm,textheight=247mm,centering]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns}
\definecolor{ink}{HTML}{163656}
\definecolor{teal}{HTML}{006962}
\definecolor{rust}{HTML}{A64219}
\definecolor{wash}{HTML}{EFF6F5}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=ink,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem*{question}{Question}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\le_{\!*}}
\newcommand{\cx}{\preceq_{\rm cx}}

\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\atproof}[1]{\phantomsection\label{#1}}
\newcommand{\go}[2]{\hyperref[#1]{\ref*{#1}}\quad\hyperref[#2]{p.\,\pageref*{#2}}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\front}{{\small\tableofcontents}\section*{Table of results}}
\newcommand{\tablehead}{\toprule\textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Result\ \ Proof}\\\midrule}
\newcommand{\setup}{\small\renewcommand{\arraystretch}{1.19}\setlength{\tabcolsep}{4pt}}
\newcommand{\openpaper}{\maketitle\advance\abovedisplayskip by -1pt\advance\belowdisplayskip by -1pt}
\newcommand{\F}{\mathbb F}
\newcommand{\HS}{\mathrm F}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\gam}{\operatorname{Gamma}}
\newcommand{\Be}{\operatorname{Beta}}
\title[The Gaussian matrix S-inequality]{The Gaussian \(S\)-inequality for all\\ right-invariant matrix norms}
\hypersetup{pdftitle={The Gaussian S-inequality for all right-invariant matrix norms}}
\subjclass[2020]{Primary 60G15, 60E15. Secondary 52A40, 62H10}
\keywords{Gaussian measure, star order, matrix norm, Wishart distribution, Stein kernel}
\hypersetup{pdftitle={The Gaussian S-inequality for all right-invariant matrix norms},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
Among convex sets of matrices invariant under right orthogonal, unitary or compact symplectic multiplication, a cylinder on one row has the least Gaussian mass after dilation at fixed initial mass. The inequality is strict even to first order unless the set is a cylinder. In particular the square of every such seminorm is below a Gamma variable in star order, with shape half the real dimension of one row. A variance deficit controls the mean square distance to one row uniformly in the number of rows. We prove a conditional Stein bound, a beta comparison on balls and a comparison for suprema of fidelities on symmetric cones. The proof varies the weights of the supporting orbits separately. Interior stationarity prescribes the logarithmic slope of each contribution to the radial density.
\end{abstract}
\openpaper

\front
{\setup\noindent
\begin{tabularx}{\linewidth}{@{}L{.292\linewidth}YL{.158\linewidth}@{}}
\tablehead
All right-invariant seminorms, arbitrary row count & Sharp dilation, strict derivative and all equality cases & \go{main}{pmain}\\
Squared seminorm, mean \(\mu\) & Conditional Stein kernel at most \(\mu s/b\), including the radial formula with atoms & \go{stein}{pstein}\\
Heat average at every time & Clipped Gamma bound and quadratic variation at each strike & \go{accum}{paccum}\\
Fixed row dimension, any number of rows & A quantitative row approximation from the variance deficit & \go{stable}{pstable}\\
Density proportional to \((1-|X|^2)^a\) on the ball, \(a\ge0\) & Beta star order, also for several independent right actions & \go{ball}{pball}\\
Simple symmetric cone, \(c=\dim V/\rank V,\ \beta\ge c-1/2\) & Gamma star order for the supremum of squared fidelities & \go{jordan}{pjordan}\\
Several row spaces, unrelated column counts & The least row dimension gives the sharp common comparison & \go{product}{pproduct}\\
Orthogonal or overlapping sections, row dimensions at least two & A sharp extension to nonconvex sets and overlapping subspaces & \go{sections}{psections}\\
\bottomrule
\end{tabularx}}
\medskip
\section{The cylinder and the derivative}
Let \(G\) have \(m\) rows and \(k\) columns over \(\F=\R,\C\) or the quaternions \(\mathbb H\), with independent standard normal real components. Put
\[
 \delta=\dim_{\R}\F,\qquad d=\delta k,\qquad b=d/2 .
\]
Write \(H_d,h_d\) for the distribution function and density of \(\chi_d\), so
\(h_d(r)=2^{1-b}r^{d-1}e^{-r^2/2}/\Gamma(b)\).
Let \(N\) be a nonzero seminorm with \(N(XU)=N(X)\) for every \(\F\)-unitary \(U\).
For \(P(r)=\Prob\{N(G)\le r\}\) put \(x=H_d^{-1}(P(r))\).

\begin{theorem}\label{main}
For every \(m,k\ge1\) and \(r>0\),
\[
 \boxed{\quad rP'(r)\ \ge\ xh_d(x),\qquad P(tr)\ \ge\ H_d(tx)\quad(t>1).\quad}
\]
The second inequality reverses for \(0<t<1\). Equality in the derivative at one radius, or in dilation at one pair of distinct radii, holds precisely for \(N(X)=c\norm{v^*X}_2\), \(c>0,\ \norm v=1\).
The same conclusions hold for \(AG\) with deterministic \(A\), provided \(N(A\,\cdot)\ne0\), with the equality condition on this pullback.
\end{theorem}

In particular, the conclusion holds on every Gaussian support with common row covariance. A closed invariant convex set of intermediate mass contains a neighborhood of zero on that support, by symmetry and convexity. Its gauge gives the set version. For \(V=N(G)^2\), the ratio of its quantile to the corresponding \(\gam(b,1)\) quantile is nonincreasing. We denote this star order by \(V\st\gam(b,1)\), using scale as the second parameter. For standard proper complex entries divide \(G\) by \(\sqrt2\). In that convention the one-row square has law \(\gam(k,1)\).

\subsection*{Earlier comparisons}
For one real column this is the strip theorem of Lata{\l}a and Oleszkiewicz \cite[Theorem 1]{LO}. Nayar and Tkocz proved the complex comparison for complete Reinhardt sets \cite{NT} and treated Gamma product measures on ideals \cite{NT2}. My earlier paper \cite{EE} proves the common-phase case by reciprocal multiaffine Laplace transforms and gives a two-row comparison and a heat method for certain matrix norms. Its stronger nuclear comparator for an unweighted rectangular Gaussian matrix depends on both dimensions. Here we ask for the best parameter valid for \emph{every} norm with the specified right action. A single row makes any larger shape impossible, for instance by the relative variance.

A supporting functional on a matrix space sweeps out an orbit. Its support value is a nuclear norm, which may involve every singular value of the matrix. The law of the maximum of several such values can have a density whose logarithm changes curvature. The next argument uses concavity before summing.

\section{Varying the weights of a maximum}
Let \(X=R\Theta\), with independent radius and direction, and let \(A_i\ge0\) be finitely many continuous one-homogeneous functions. In the Gaussian applications \(R\sim\chi_D\). More generally take \(R\sim\chi_D\) for any \(D>0\) and any compact direction space with a probability measure. Suppose each \(A_i\) is positive almost surely and distinct positive weighted terms tie with probability zero, after proportional terms have been identified. Write
\[
 M=\max_i w_i A_i(X),\qquad p(r)=\Prob(M\le r),\qquad
 f_i(r)\,dr=\Prob(M\in dr,\ i\text{ attains the maximum}).
\]
Weights are nonnegative and zero weights are omitted. Write \(f=p'=\sum f_i\). A term which wins on a positive set of directions has \(f_i>0\) on the whole half-line.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[wash,rounded corners] (0,0) rectangle (7.35,5.45);
\fill[ink!4,rounded corners] (7.55,0) rectangle (14.9,5.45);
\node[ink,anchor=west] at (.28,5.05) {\bfseries A separate weight for each support};
\begin{scope}[shift={(3.6,2.65)},scale=.84]
\fill[teal!12] (-2,1.55)--(.9,1.55)--(2,.45)--(2,-1.55)--(-.9,-1.55)--(-2,-.45)--cycle;
\draw[ink!40,->] (-3,0)--(3,0);
\draw[ink!40,->] (0,-2.3)--(0,2.3);
\draw[very thick,ink] (-2,-.45)--(-2,1.55)--(.9,1.55) (2,.45)--(2,-1.55)--(-.9,-1.55);
\draw[very thick,teal] (.9,1.55)--(2,.45) (-.9,-1.55)--(-2,-.45);
\draw[rust,thick,dashed] (.38,1.55)--(2,-.07) (-.38,-1.55)--(-2,.07);
\draw[rust,thick,->] (1.45,1)--(1.19,.74);
\draw[rust,thick,->] (-1.45,-1)--(-1.19,-.74);
\node[teal] at (2.51,1.45) {\(w_i A_i=1\)};
\fill[ink] (0,0) circle(1.8pt);
\end{scope}
\node[ink] at (3.68,.43) {\(\partial_{\log w_i} p(r)=-r f_i(r)\)};
\begin{scope}[shift={(7.55,0)}]
\node[ink,anchor=west] at (.27,5.05) {\bfseries The individual ratios at a maximum};
\draw[->,ink] (.66,1.05)--(6.94,1.05) node[below] {\(r\)};
\draw[->,ink] (.66,1.05)--(.66,4.43);
\draw[dashed,ink!65] (3.65,1.05)--(3.65,4.53);
\draw[ink!70,dashed] (.75,4.12)--(6.65,4.12);
\node[below] at (3.65,1.05) {\(1\)};
\draw[teal,very thick,domain=-2.82:2.82,samples=70] plot ({3.65+\x},{4.12-.22*\x*\x});
\draw[rust,very thick,domain=-2.22:2.22,samples=70] plot ({3.65+\x},{4.12-.56*\x*\x});
\node[ink,fill=ink!4,inner sep=1.6pt] at (3.65,2.04) {\(\log\frac{f_i(r)/h_d(xr)}{f_i(1)/h_d(x)}\)};
\node[ink] at (3.65,.39) {Interior tangents are horizontal at \(1\).};
\end{scope}
\end{tikzpicture}
\caption{The diagonal constraint moves while the others stay fixed. Its mass derivative isolates one density. Interior stationarity of the dilation deficit sets each logarithmic derivative to zero. The curves illustrate the resulting upper bounds. The proof sums the bounds only after taking tangents.}
\label{fig}
\end{figure}

\begin{lemma}\label{variation}
Suppose, for some \(d>0\) and every choice of weights, each nonzero contribution satisfies
\begin{equation}\label{lc}
  r\longmapsto e^{r^2/(2w_i^2)} f_i(r)/r^{d-1}\quad\text{is log-concave}.
\end{equation}
Suppose also \(A_i(X)\) stochastically dominates \(\chi_d\). Then \(p'(1)\ge J(p(1))\), where
\(J(v)=z h_d(z)\), \(z=H_d^{-1}(v)\), with \(J(0)=J(1)=0\).
For weights bounded by \(L>0\) this lower bound admits a strictly positive improvement on any compact subinterval of \(0<v<H_d(1/L)\), depending only on \(d,L\) and the subinterval.
\end{lemma}
\begin{proof}
Put \(m(\theta)=\max w_i A_i(\theta)\). Conditioning on the direction gives
\(p(r)=\E H_D(r/m)\); the integrand at \(m=0\) is one. Insert the indicator of the winning index in \(\E[h_D(r/m)/m]\) to obtain \(f_i\). The Gaussian factor bounds the integrands and all their radial derivatives on compact positive intervals. Dominated differentiation, using uniqueness almost surely, gives
\[
 \partial_{\log w_i}p(1)=-f_i(1),\qquad
 \partial_{\log w_i}f(1)=-f_i(1)-f_i'(1).
\]
In the second formula one differentiates the full density, so no moving interface is differentiated.

Maximize \(B(p(1))-f(1)\) on \(0\le w_i\le L\), first with \(B=J\).
Continuity includes the all-zero choice by the radial formulas. A positive maximum has \(p=p(1)\in(0,1)\), and \(x=H_d^{-1}(p)\le1/w_i\) for every positive weight. At the maximum,
\[
    f_i'(1)/f_i(1)\ \ge\ B'(p)-1
\]
for each winning term, with equality at interior weights. The direction is important at the upper constraint, where the left derivative of the objective is nonnegative. Apply the tangent inequality in \eqref{lc} on \(0<r\le1\). It gives
\begin{equation}\label{tangent}
 \frac{f_i(r)}{f_i(1)}
 \le r^{d-1}\exp\!\left((B'(p)-d)(r-1)-\frac{(r-1)^2}{2w_i^2}\right).
\end{equation}
Since \(J'(p)=d-x^2\), replacing \(w_i^{-2}\) by \(x^2\) bounds the right side by \(h_d(xr)/h_d(x)\). Integrating and summing yields
\(p\le f(1)p/J(p)\), a contradiction.

For the improvement, replace \(w_i^{-2}\) in \eqref{tangent} by
\(\max(x^2,L^{-2})\), and denote the integral of this new right side by \(I_B(p)\). On \(0<p<H_d(1/L)\) we have \(J(p)I_J(p)<p\). Take \(B=J+\eps\eta\), where \(\eta\) is a smooth nonnegative function supported compactly in that open interval and equal to one on the chosen subinterval. Uniform continuity on the support gives \(B I_B\le p\) there for small \(\eps>0\). Elsewhere the original bound applies. The same contradiction proves the assertion.
\end{proof}

\section{The density on a supporting orbit}
Use the real inner product \(\Re\tr(X^*Y)\). For a matrix \(B\) of Frobenius norm one put
\[
 A_B(X)=\max_U\Re\tr(B^* XU)=\norm{B^* X}_* ,
\]
where the star on a norm denotes the sum of singular values. Both the equality and the attainment follow from singular value decomposition. Duality and invariance express \(N\) as a compact supremum of \(w A_B\), with \(w\) the Frobenius length of a polar vector. The largest \(w\) equals the Euclidean Lipschitz constant. Two such functions coincide precisely when \(BB^*\) agrees, as is seen on rank-one arguments.

We give the calculation which determines how much of the radial power survives the integration. For an \(l\times l\) positive definite Hermitian \(S\) with eigenvalues \(s_i\), put
\[
 t=\tr S,\quad c=\delta(k-l)+\delta-1,\quad
 J_l(S)=\prod_i s_i^c\prod_{i<j}(s_i+s_j)^\delta .
\]
\begin{lemma}\label{curv}
For \(c\ge0,\ \delta>0\) the function
\(J_l(S)/t^{c+\delta(l-1)}\) is log-concave. In the matrix setting \(c+\delta(l-1)=d-1\).
\end{lemma}
\begin{proof}
On diagonal increments \(q_i\), the negative second derivative of \(\log J_l\) is
\[
 c\sum_i\frac{q_i^2}{s_i^2}+
 \delta\sum_{i<j}\frac{(q_i+q_j)^2}{(s_i+s_j)^2}
 \ \ge\ (c+\delta(l-1))\frac{(\sum_i q_i)^2}{t^2}.
\]
Use Cauchy--Schwarz and \(\sum s_i^2\le t^2\). For \(l\ge2\) use also
\(\sum_{i<j}(s_i+s_j)^2=(l-2)\sum s_i^2+t^2\le(l-1)t^2\).
This proves concavity of the symmetric logarithm in the eigenvalues. Spectral concavity follows from majorization. Indeed a diagonal in any other orthonormal basis is a doubly stochastic average of the eigenvalues. Diagonalize a convex combination and apply the scalar concavity there to the two diagonals.
\end{proof}

\begin{prop}\label{orbit}
For every finite maximum \(M=\max_i w_i A_{B_i}(G)\), condition \eqref{lc} holds. Each \(A_B(G)\) dominates \(\chi_d\) stochastically, strictly at every positive radius when \(\rank B>1\).
\end{prop}
\begin{proof}
Fix one index, write \(l=\rank B\), and choose coordinates so the nonzero part of \(B\) is diagonal with entries \(a_j>0,\ \sum a_j^2=1\). Write \(D=\diag(a_j)\), let \(X_0\) be the top \(l\) rows, and put \(Y=DX_0\). After a common right rotation the full matrix has the form
\[
 X(S,Z)=\begin{pmatrix} D^{-1}[S\ \ 0]\\ Z \end{pmatrix},
 \qquad S=(YY^*)^{1/2}>0 .
\]
Here \(A_B(X)=t=\tr S\). Given the top rows, the rotation leaves the independent Gaussian law of the remaining rows unchanged. Every competitor keeps its value. The joint density in \(S,Z\), up to a positive constant, is
\begin{equation}\label{polar}
       J_l(S)\exp\big(-(\norm{D^{-1}S}_{\HS}^2+\norm Z_{\HS}^2)/2\big).
\end{equation}
To check the volume element, first push ordinary volume on \(Y\) to \(W=YY^*\). The pushforward on the open cone is smooth and positive by the submersion formula with compact fibers over compact sets. The omitted rank strata are null. Left multiplication by a diagonal positive matrix with entries \(v_i\) multiplies volume by \(\prod v_i^{\delta k}\) and the induced congruence multiplies Hermitian volume by \(\prod v_i^{2+\delta(l-1)}\). Orthogonal changes preserve both. Transitivity gives the density \(\prod\lambda_i(W)^{\delta(k-l+1)/2-1}\). The differential \(S\mapsto S^2\) has factors \(2s_i\) on the diagonal and \(s_i+s_j\) in each off-diagonal direction. Multiplication gives \eqref{polar}.

The condition that this index wins is the convex cone
\[
 \mathcal D=\{(S,Z):S>0,\quad
       w_j A_{B_j}(X(S,Z))\le w_i\tr S\ \text{for all }j\}.
\]
Ties between distinct normalized orbits with positive weights have probability zero. Indeed on the dense open locus of maximal row rank for each polar image, both functions are differentiable. At a density point of their equality set their gradients agree. A norming matrix for \(w_i A_{B_i}\) is \(w_i B_i U\), and differentiability forces this to be its gradient. Equality of gradients therefore forces equality of \(w_i^2 B_iB_i^*\), giving identical terms.

On the trace slice write \(S=tD^2+V\) with \(\tr V=0\). Then
\[
  \norm{D^{-1}S}_{\HS}^2=t^2+\norm{D^{-1}V}_{\HS}^2.
\]
Thus at \(r=w_i t\), the left side of \eqref{lc} is a positive constant times
\begin{equation}\label{integral}
 \int \1_{\mathcal D}(S,Z)\,
 \frac{J_l(S)}{t^{d-1}}\,
 e^{-(\norm{D^{-1}V}_{\HS}^2+\norm Z_{\HS}^2)/2}\,dV\,dZ .
\end{equation}
The integrand is log-concave jointly in \(t,V,Z\) by Lemma~\ref{curv}. Prékopa's marginal theorem \cite[Theorem 3.3]{SW} proves the assertion. The continuous radial version agrees on the interior, since a positive log-concave function is continuous there.

For a single support, the ratio to \(h_d\) is log-concave and bounded below for all large \(t\) by a positive constant times \(t^{\deg J_l-(d-1)}\). Restrict the integral to a fixed small ball about \(V=Z=0\). The exponent equals
\[
 (l-1)c+\delta(l-1)(l-2)/2\ \ge0 .
\]
A positive log-concave function with that lower bound is nondecreasing. Hence the density ratio crosses one in the direction giving stochastic dominance. For \(l>1\) the small-ball probability has order \(t^{dl}\), by norm equivalence on the top rows. This makes the comparison strict at every finite positive threshold. Rank one gives \(\chi_d\) directly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]\atproof{pmain}
Lemma~\ref{variation} and Proposition~\ref{orbit} apply after dividing the seminorm by \(r\). Finite maxima from the polar converge uniformly on the unit sphere to \(N\). The radial formulas pass both the mass and its derivative to the limit, and retain the strict improvement whenever \(x<r/L\), with \(L\) the Lipschitz constant of \(N\). If \(x=r/L\), a polar vector of length \(L\) must have rank one by strict single-support dominance. Its cylinder contains the sublevel of \(N\) with equal probability. The two sets agree by full support and convexity. This identifies the gauge.

Finally the derivative inequality says that \(H_d^{-1}(P(r))/r\) is nondecreasing, strictly so off the cylinder case. Integration proves the finite-dilation claims.
\end{proof}

\begin{cor}\label{product}
On a direct sum of matrix spaces over possibly different fields, take standard independent Gaussian components and allow an independent right action on each summand. Theorem~\ref{main} holds with \(d=\min_i \delta_i k_i\). Equality requires one row in a summand of least row dimension.
\end{cor}
\begin{proof}\atproof{pproduct}
A support is \(\sum_j a_j A_{B_j}(X_j)\), with \(a_j>0\) on active summands and \(\sum a_j^2=1\). In their product coordinates the trace is \(t=\sum a_j t_j\). The density factor is the product of the \(J_{l_j}\). Its negative log Hessian in any direction is at least
\[
 \sum_j(d_j-1)\dot t_j^2/t_j^2\ \ge\
 (d-1)\dot t^2/t^2
\]
by Cauchy--Schwarz. The minimum of the quadratic energy on the trace slice occurs at \(S_j=a_j t D_j^2,\ Z_j=0\), and equals \(t^2\). Inactive blocks remain ordinary Gaussian variables. Thus \eqref{integral} and the lower bound at infinity apply with the product Jacobian. The small-ball exponent is \(\sum_j d_j l_j\) over active blocks. It equals \(d\) only in the stated case. The variation and limiting arguments are unchanged.
\end{proof}

\section{Conditional covariance and mean matching}
Write \(V=N(G)^2\), \(\mu=\E V\), \(\theta=\mu/b\), \(g\) for its density, and \(Z\sim\gam(b,1)\). The canonical Stein kernel is
\[
 \tau(s)g(s)=\int_s^\infty(v-\mu)g(v)\,dv .
\]
For a smooth test with compactly supported derivative, integration gives
\(\Cov(V,\varphi(V))=\E[\tau(V)\varphi'(V)]\).
The radial covariances below allow a seminorm with a kernel or constant angular pieces.

\begin{theorem}\label{stein}
For every positive \(s\),
\[
 \tau(s)\le\theta s,\qquad V\cx\theta Z .
\]
The first inequality is strict everywhere except for the cylinders of Theorem~\ref{main}. Put \(a=md/2\), \(S=\norm G_{\HS}^2/2\), \(Q=2N(G/\norm G_{\HS})^2\), \(\nu=\mathcal L(Q)\), and
\[
 K(q)=\Cov(Q,\1_{\{Q>q\}}),\qquad
 p_q(s)=s^{a-1}q^{-a}e^{-s/q}/\Gamma(a).
\]
Then the sharp conditional inequality is equivalently
\begin{equation}\label{angle}
 a\int_0^\infty q^{-1}p_q(s)K(q)\,dq
 \ \le\ \int_{(0,\infty)}(\theta-q)p_q(s)\,\nu(dq).
\end{equation}
For standard matrix Brownian motion \(B_t\) put \(u_l(x)=\E N(x+\sqrt l\,G)^2\). With \(V=N(B_1)^2\), one also has
\begin{equation}\label{heat}
 \E\left[\left.\ip{\nabla N^2(B_1)}
       {\int_0^1\nabla u_{1-t}(B_t)\,dt}\right|V=s\right]\le \theta s
\end{equation}
in the continuous version. The conditional average on the left equals \(\tau(s)\).
\end{theorem}
\begin{proof}\atproof{pstein}
For completeness, let \(T\) be the increasing transport from \(Z\) to \(V\), and \(g_b\) the density of \(Z\). Theorem~\ref{main} gives \(T'(x)\le T(x)/x\). Weighting by \(x g_b(x)/b\) makes the decreasing ratio \(T(x)/x\) have mean \(\theta\). Its covariance with an upper interval indicator is nonpositive. Therefore
\[
 \theta T(x)-\tau(T(x))=
 \theta(T(x)-xT'(x))+
 \frac{T'(x)}{g_b(x)}\int_x^\infty(\theta z-T(z))g_b(z)\,dz\ge0.
\]
Both terms are nonnegative and the first is strict off the equality class. This is the star-to-Stein calculation of \cite[\S7]{EE}. The decreasing ratio also gives a single crossing of the quantiles at matched means, hence the convex order by integrating upper quantiles.

Since \(V=SQ\) with \(S\sim\gam(a,1)\) independent of \(Q\), apply Gamma integration by parts in \(S\) and the elementary identity
\(\Cov(Q,h(Q))=\int h'(q)K(q)\,dq\). They give
\[
 \tau(s)g(s)=s\int q p_q(s)\,\nu(dq)+as\int q^{-1}p_q(s)K(q)\,dq .
\]
Indeed the first term comes from \(V-aQ\), and the second from \(a(Q-\E Q)\) with \(h(q)=\E\varphi(Sq)\). The exponential controls every reciprocal power near zero, locally uniformly for positive \(s\). This proves \eqref{angle} without a density assumption on the angular law.

The two Doob martingales for \(V\) and \(\varphi(V)\) have cross variation with expected terminal value
\[
 \int_0^1 \E\ip{\nabla u_{1-t}(B_t)}
 {\E[\varphi'(V)\nabla N^2(B_1)\mid B_t]}\,dt .
\]
This follows by Itô's formula for the heat extensions up to \(1-\eps\) and passage in \(L^2\). The gradients exist almost everywhere and have at most linear growth, so convolution differentiates weakly and the limit follows by conditional Jensen. The expectation is \(\Cov(V,\varphi(V))\). Conditioning the integrand on \(V\) now identifies the continuous version in \eqref{heat}. In particular the bound concerns an averaged cross variation. A pointwise heat-gradient bound for all means fails \cite[Proposition 2.11]{EE}.
\end{proof}

\begin{cor}\label{powers}
For \(-b<s<\infty,\ s\ne0\),
\[
 V^s/\E V^s\cx Z^s/\E Z^s,\qquad
 \log V-\E\log V\cx\log Z-\E\log Z.
\]
For \(-b<p<q<\infty\), using geometric means at zero,
\[
 \frac{\norm V_q}{\norm V_p}
 \le\frac{(\Gamma(b+q)/\Gamma(b))^{1/q}}{(\Gamma(b+p)/\Gamma(b))^{1/p}} .
\]
The bounds are sharp on one row.
\end{cor}
\begin{proof}
The transport bounds \(T(x)\) below by \(T(1)x\) for \(x\le1\) and above by \(T(1)x\) for \(x\ge1\). This gives integrability. For negative powers both the quantile order and the exponent reverse. Thus the normalized quantiles cross once for either sign. The logarithms have decreasing quantile difference. Apply the power comparison at \(p\) to \(u^{q/p}\) for \(p,q\) of the same sign, using concavity when \(0<q/p<1\). Continuity at zero and multiplication of the two bounds handle the remaining cases.
\end{proof}

\subsection{Conditional means and accumulated quadratic variation}
The comparison extends to nonhomogeneous functions. If \(h\) is a nonnegative continuous convex right-invariant function with \(h(tx)\le t h(x)\) for \(t\ge1\), then \(h(G)^2\st Z\) whenever \(h(G)>0\) almost surely. Indeed
\(t\{h\le r\}\subseteq\{h\le tr\}\).
Apply Theorem~\ref{main} to the initial set and invert the resulting distribution inequality using generalized quantiles. This argument allows an atom at a positive minimum. In particular, for independent Gaussian rows in \(G'\), arbitrary compatible deterministic matrices \(A,C\) and \(p\ge1\), one can take
\[
                h(x)=\big(\E N(Ax+CG')^p\big)^{1/p}.
\]
Minkowski gives convexity, and Jensen after adding independent Gaussian noise shows that increasing the noise scale increases the expectation of the \(p\)-th power. Factoring out \(t\) proves the dilation condition.

\begin{prop}\label{accum}
Let \(M_t=u_{1-t}(B_t)\), \(0\le t\le1\), in the normalization of Theorem~\ref{stein}. Then \(M_T\st Z\) at every \(T\), and with \(a_T=(1-T)\mu\) one has
\[
 M_T\cx W_T:=\max(a_T,c_T Z),\qquad
                  \E W_T=\mu .
\]
Here \(c_0=0\) and the mean condition determines \(c_T>0\) for \(T>0\). The reference is maximal in convex order given this lower bound, mean and star comparison. For every \(r>0\),
\begin{equation}\label{occupation}
 \frac{d}{dr}\int_0^T
 \E\big[\1_{\{M_t\le r\}}|\nabla u_{1-t}(B_t)|^2\big]\,dt
 \le 2\big(\E(W_T-r)_+-(\mu-r)_+\big).
\end{equation}
At \(T=1\) the inequality is equality at every strike for a cylinder, and strict at every positive strike for every other seminorm.
\end{prop}
\begin{proof}\atproof{paccum}
Apply the preceding comparison with \(p=2\). The even convex heat average has minimum \(u_{1-T}(0)=a_T\). Below the clipping point the quantile of any competitor lies above or on the floor. Above that point its ratio to the reference decreases, so mean matching gives the convex order. The clipped law itself satisfies the hypotheses.

Itô's formula for smooth tests gives the measure on the left before differentiation, evaluated against a second derivative, as twice the difference of the terminal and initial test expectations. More explicitly take a continuous compactly supported \(\psi\) on \((0,\infty)\) and test with \(x\mapsto\int(x-r)_+\psi(r)\,dr\). Fubini identifies the density of the accumulated measure as
\(2(\E(M_T-r)_+-(\mu-r)_+)\), continuous in \(r\). Passage to \(T=1\) follows by square integrability. At the final time \(W_1=\theta Z\). Strict quantile-ratio decrease and full support imply strict stop-loss comparison at every positive strike off the cylinder case, by integrating the strictly single-crossing distribution functions.
\end{proof}
Thus \eqref{occupation} bounds the quadratic variation integrated over time on each level, whereas \eqref{heat} conditions a cross variation on the terminal value. The pointwise-in-time inequality
\[
 \E[|\nabla u_{1-t}(B_t)|^2\mid M_t]\le
               4L^2(M_t-d(1-t)L^2)
\]
with \(L\) the Lipschitz constant would require additional control of the time derivative of the accumulated measure. Neither identity asserts this stronger conditional estimate.

\section{Stability with an arbitrary number of rows}
A variance close to the largest possible variance forces a row approximation on the original Gaussian space. The number of rows plays no role in the bound.

\begin{theorem}\label{stable}
Normalize \(\E N(G)^2=d\) and put \(\mathcal E=2d-\Var(N(G)^2)\). Then \(\mathcal E\ge0\), and for a constant depending only on \(d\) there is a unit vector \(v\) such that
\[
 \E\big(N(G)-\norm{v^*G}_2\big)^2+
 \E\big|N(G)^2-\norm{v^*G}_2^2\big|
                         \le C_d\sqrt{\mathcal E}.
\]
\end{theorem}
\begin{proof}\atproof{pstable}
Let \(Y\sim\chi_d^2\) and \(q\) be the increasing quantile transport from \(Y\) to \(V=N(G)^2\). By Theorem~\ref{main} the ratio \(q(y)/y\) decreases. It crosses one at \(y_0\) by mean matching, unless it is identically one, when the result follows by rigidity. Thus
\[
 \mathcal E=\E[(Y-q(Y))(Y+q(Y)-2y_0)]
              \ge \E[|Y-q(Y)|\,|Y-y_0|].
\]
In particular on \(1\le y\le4\),
\begin{equation}\label{closeq}
                   |q(y)/y-1|\le C_d\mathcal E .
\end{equation}
Indeed if the ratio exceeds one it exceeds one by at least as much on \([1/4,1/2]\), where \(y_0\ge1\). If it is less than one, use \([5,6]\) and \(y_0\le4\). Both intervals have positive \(Y\)-probability.

We record the size of the improvement in Lemma~\ref{variation}. If \(x\in[1,2]\), \(p_0=H_d(x)\), \(0<\eta\le1\), and \(L_0^{-2}\ge x^2+\eta/2\), then for a maximum with weights bounded by \(L_0\) and \(p(1)=p_0\) one has
\begin{equation}\label{improve}
                    f(1)\ge J(p_0)+c_d\eta^2 .
\end{equation}
To see this, in the proof of the lemma use a smooth bump of height \(\alpha\eta^2\) at \(p_0\) supported on \(|p-p_0|\le c\eta\), with slope bounded by \(C\alpha\eta/c\). Take \(c>0\) depending only on \(d\) so that throughout this interval \(z=H_d^{-1}(p)\) lies in \([1/2,3]\) and \(L_0^{-2}\ge z^2+\eta/4\). The factor \(\exp(-\eta(r-1)^2/8)\) in the improved integral gives \(p-J(p)I_J(p)\ge c'_d\eta\), by integrating on \(1/4\le r\le1/2\). Changing \(J\) to the perturbed function changes the product by at most \(C'_d\alpha\eta\), by \eqref{tangent} on the compact parameter range for \(z\). Taking \(\alpha\) sufficiently small proves \eqref{improve}. The bound passes to compact suprema with the same bump.

Let \(L\) be the Lipschitz constant of \(N\). Single-support dominance gives \(L\le1\). Put \(\eta=1-L^2\) and \(r(x)=\sqrt{q(x^2)}\). We claim \(\eta\le C_d\sqrt{\mathcal E}\). It suffices to consider small \(\mathcal E\) and \(\eta>2C_d\mathcal E\) with the constant of \eqref{closeq}. Then \(r(x)^2/L^2\ge x^2+\eta/2\) on \([1,2]\). Apply \eqref{improve} to \(N/r(x)\) with \(L_0=L/r(x)\). Since \(P(r(x))=H_d(x)\),
\[
       \frac{d}{dx}\log r(x)\le
       \frac{h_d(x)}{xh_d(x)+c_d\eta^2}\le \frac1x-c_d''\eta^2.
\]
Integration and \eqref{closeq} give the claim.

Take a longest polar vector \(LB\), with singular values of \(B\) given by \(a_1\ge a_2\ge\cdots\), \(\sum a_i^2=1\). If there are two or more, the square of the nuclear norm of the weighted rows is at least the squared Frobenius norm plus twice the area of the parallelogram on the first two weighted rows. Indeed compression to two rows decreases both of the first two singular values, and their product on the compression is this area, the square root of the Gram determinant. Consequently
\[
        d\ge L^2\E A_B(G)^2\ge L^2(d+2c_{\F,k}a_1a_2)
\]
with positive expected unweighted area \(c_{\F,k}\) since \(k\ge2\). There are at most \(k\le d\) singular values and \(a_1\ge1/\sqrt k\). Thus \(1-L^2a_1^2\le C_d\eta\), also for rank one or \(L^2\le1/2\). With \(v\) the first left singular vector and \(R=\norm{v^*G}_2\), we have \(N(G)\ge La_1 R\). Equal second moments now give
\(\E|N(G)^2-R^2|=2\E(R^2-N(G)^2)_+\le 2d(1-L^2a_1^2)\).
This bounds the squared difference as well.
\end{proof}

\begin{cor}\label{infinite}
Let \(W=\sum_{i\ge1} T_i G_i\) converge in \(L^2\) in a real Banach space, where \(G_i\) are independent standard \(\F\)-rows of length \(k\) and \(T_i\) are real linear. Suppose a nonzero continuous seminorm on this Gaussian support is invariant on finite sums under common right rotations of the rows. The star order, mean-matched convex order and Theorem~\ref{stable} hold with a unit row coefficient vector in \(\ell^2(\F)\). Equality in the sharp variance bound identifies one row almost surely.
\end{cor}
\begin{proof}
Finite sums give the comparisons by passage in distribution. For star order the limit has a continuous strictly increasing distribution on positive levels. Indeed its sublevel probabilities are log-concave in the radius by Gaussian log-concavity on finite sums and passage at continuity points. Every positive sublevel has positive mass by independence of a small tail and the finite initial sum. Log-concavity then gives continuity on the open half-line, and a nonzero dominated linear functional gives unbounded support and excludes mass at zero. Concavity of the log distribution gives strict increase. The moment bounds in Corollary~\ref{powers} give uniform integrability of fourth powers.

For attainment in the stability proof take the weak star compact set of real linear functionals dominated by the seminorm on the closed span of the ranges. Their Gaussian \(L^2\) norms are continuous there, by uniform approximation by the finite sums. A longest one therefore exists. Its coefficients form a Hilbert--Schmidt matrix with \(k\) columns, and its rotated supports are dominated almost surely by passage from finite sums and a countable dense group subset. Its singular value decomposition involves at most \(k\) orthonormal row combinations. All finite Lipschitz constants are bounded by its length \(L\). Thus the improved derivative estimate passes in integrated form on any interval with the indicated gap, by convergence of the quantiles. More explicitly, use \eqref{closeq} for the limiting quantiles and take \( \eta>4C_d\mathcal E\). Uniform convergence on \([1,2]\) gives \(r_n(x)^2/L^2\ge x^2+\eta/2\) for the finite-sum quantiles for all large \(n\). Integrate the finite derivative estimates and take limits. The longest support argument then gives the same conclusion.
\end{proof}
\section{A beta comparison on the ball}
Let \(D\) be the total real dimension in Theorem~\ref{main} or Corollary~\ref{product}, and use \(d\) from that result. Let \(X\) have density proportional to
\((1-|X|^2)^a\) on the open Euclidean unit ball, \(a\ge0\).

\begin{theorem}\label{ball}
For every seminorm in these statements,
\[
 N(X)^2\st\Be\big(d/2,\ (D-d)/2+a+1\big).
\]
The law on the right is attained on one row of least dimension. In particular, for a uniform direction \(\Theta\) and an independent \(B\sim\Be(D/2,1)\), this gives a sharp comparison for \(B N(\Theta)^2\).
\end{theorem}
\begin{proof}\atproof{pball}
Write \(H,h\) for the reference distribution and density on the \emph{radius} scale. Here \(h(r)=C r^{d-1}(1-r^2)^\rho\) with \(\rho=a+(D-d)/2\) on \((0,1)\). We first take \(a>0\). For a weighted support the coordinates used in \eqref{integral} give
\[
 f_i(r)=C_i\int_{\mathcal D_i} J_i(r,y)
          (1-r^2/w_i^2-\norm y^2)_+^a\,dy .
\]
Here the trace coordinate has been rescaled to \(r\), \(y\) collects all transverse coordinates after a fixed linear change, and the indicator refers to \((r,y)\). If \(p_i=\deg J_i\), then \(\dim y=D-1-p_i\), by the volume formula. The function \(J_i(r,y)/r^{d-1}\) is log-concave on its cone.

For \(0<x\le1/w_i\) set
\[
       v=\frac r{\sqrt{1-x^2 r^2}},\qquad
       z=\frac y{\sqrt{1-x^2 r^2}}.
\]
In the slice integral all powers of \(1-x^2r^2\) cancel in the ratio \(f_i(r)/h(xr)\). Indeed their exponent before division is
\(a+(\dim y+p_i-d+1)/2=\rho\). Up to a constant the ratio becomes
\[
 \int \1_{\mathcal D_i}(v,z)\frac{J_i(v,z)}{v^{d-1}}
    \big(1-(w_i^{-2}-x^2)v^2-\norm z^2\big)_+^a\,dz.
\]
Thus it is log-concave in \(v\). For a single term at \(x=1/w_i\), the small transverse ball used in Proposition~\ref{orbit} again gives a polynomial lower bound at infinity. The ratio is nondecreasing, proving stochastic dominance.

Fix \(t>1\). Maximize \(H(tH^{-1}(p(1)))-p(t)\) over all weights, allowing zero and infinity. The objective extends continuously by zero at a tuple with an infinite weight, and at the all-zero tuple. At a positive maximum, \(0<p(1)<1,\ p(t)<1\), and \(x=H^{-1}(p(1))\le1/\max w_i\). Since \(M(X)\le\max w_i\), we have \(t<\max w_i\) and \(tx<1\). The radial density of \(|X|\) vanishes continuously at one, so the same first-variation calculation gives
\[
 \frac{f_i(t)}{h(tx)}=\frac{f_i(1)}{h(x)}
\]
for each contributing term. Among maximizers choose one with the fewest positive weights. If \(f_i(1)=0\), the term never wins above \(1\), up to null sets. Deleting it leaves both masses unchanged, a contradiction. Now log-concavity in \(v\) bounds each ratio above by its common endpoint value below \(1\), and below by that value between \(1\) and \(t\). Integrate first below \(1\), where \(p(1)=H(x)\), to see that the sum of the endpoint ratios is at least \(x\). Integrating between the endpoints gives \(p(t)-p(1)\ge H(tx)-H(x)\), a contradiction. Compact suprema follow by approximation and \(a=0\) by convergence of the ball laws. The reference follows by integrating the other \(D-d\) coordinates.
\end{proof}

\section{Fidelities on symmetric cones}
Let \(V\) be a simple Euclidean Jordan algebra of rank \(m\ge2\) with unit \(e\), product \(\circ\), trace pairing and determinant \(\Delta\). Write \(L(z)y=z\circ y\), \(P(z)=2L(z)^2-L(z^2)\), and \(\Omega\) for the open positive cone. Put \(c=\dim V/m=1+\delta(m-1)/2\), now with \(\delta\) the Peirce multiplicity. For \(A,W\) in the closed cone set
\[
 \mathcal F_A(W)=\tr\sqrt{P(A^{1/2})W}.
\]
Thus \(\mathcal F_A^2\) is the squared fidelity with no trace normalization. Use the probability density proportional to
\(\Delta(W)^{\beta-c}e^{-\tr W}\) on \(\Omega\), where \(\beta>c-1\).
The spectral theorem, Peirce decomposition, quadratic representation identities and Gamma integral used below are as in \cite[Chs.~II--IV, VII]{FK}.

\begin{theorem}\label{jordan}
For \(\beta\ge c-\tfrac12\) and any compact family \(\mathcal A\) of positive semidefinite elements containing a nonzero one,
\[
 \sup_{A\in\mathcal A}\mathcal F_A(W)^2\st\gam(\beta,1).
\]
This includes arbitrary positive common changes of scale by quadratic representations and suprema of arbitrary positive linear observations. For matrix cones, every Gaussian Gram shape \(\delta k/2\), including the singular shapes, also satisfies the conclusion.
\end{theorem}

In particular a sublevel need not be convex in \(W\). For two orthogonal primitive idempotents \(e_1,e_2\), the function \(\mathcal F_e^2\) takes value one on either and two on their midpoint. A primitive observation \(\ip{u}{W}\) has the stated Gamma law by the Laplace transform, so the shape is optimal.

\begin{lemma}\label{root}
The function \(S\mapsto\mathcal F_A(S^2)\) is convex on \(\Omega\).
\end{lemma}
\begin{proof}
For interior data,
\begin{equation}\label{varfid}
 2\mathcal F_A(W)=\inf_{Z>0}
       \{\ip{Z}{W}+\ip{Z^{-1}}{A}\}.
\end{equation}
Indeed put \(Z=P(A^{1/2})Y\); the two terms become
\(\ip Y{P(A^{1/2})W}+\tr Y^{-1}\).
For \(C=P(A^{1/2})W\), the choice \(Y=C^{-1/2}\) minimizes this expression. In an eigenframe of \(C\), the diagonal of \(Y^{-1}\) dominates the reciprocals of the diagonal of \(Y\) by scalar Jensen and the doubly stochastic change of frame. Thus scalar minimization suffices. The minimizing \(Z\) satisfies \(P(Z)W=A\) by \(P(P(x)y)=P(x)P(y)P(x)\). Formula \eqref{varfid} also gives
\(\mathcal F_A(P(B)W)=\mathcal F_{P(B)A}(W)\) for \(B>0\), since \((P(B)Z)^{-1}=P(B^{-1})Z^{-1}\).

To obtain a linear support at \(S\), take \(W=S^2\) and this minimizing \(Z\). For all \(Y>0\),
\[
 \begin{pmatrix} L(P(Z)Y^{-1})&L(Z)\\L(Z)&L(Y)\end{pmatrix}\succeq0 .
\]
In fact write \(Z=P(Y^{1/2})D\), so \(P(Z)Y^{-1}=P(Y^{1/2})D^2\). If \(D=\sum d_i u_i\) is spectral, the block matrix is the sum of
\((d_i,1)^{\mathsf T}(d_i,1)\otimes L(P(Y^{1/2})u_i)\), all positive. Evaluate it on \((S,-T)\) to get
\[
       2\ip{Z\circ S}{T}\le\ip{Y^{-1}}{A}+\ip{Y}{T^2}.
\]
Taking the infimum gives a lower linear support, with equality at \(T=S\) since \(\ip{Z^{-1}}{A}=\ip Z{S^2}\). This proves convexity, also for boundary \(A\) by continuity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{jordan}]\atproof{pjordan}
Take first finitely many distinct positive definite \(A_i\) of trace one and attach arbitrary weights \(w_i\). Distinct weighted supports tie on a null set by real analyticity in the open cone. They cannot agree identically since on a primitive \(u\), \(\mathcal F_A(u)^2=\ip A u\), by \eqref{varfid} and symmetry or by rank one.

Use \(X=2W\) and for the chosen index \(A=A_i\) put \(S=\sqrt{P(A^{1/2})X}\). Then \(t=\tr S=\mathcal F_A(X)\). By Lemma~\ref{root} and the change of variables in \eqref{varfid}, every competitor is convex in \(S\), so the winning domain is a convex cone. The new density is proportional to
\[
 e^{-\ip{A^{-1}}{S^2}/2}
 \prod_j s_j^{\,2\beta-2c+1}\prod_{j<l}(s_j+s_l)^\delta .
\]
Indeed the derivative of squaring is \(2L(S)\) with the same Peirce factors as in \eqref{polar}, and a fixed quadratic representation scales the determinant by a constant. The quadratic energy on \(S=tA+V,\ \tr V=0\), splits into \(t^2+\ip{A^{-1}}{V^2}\). Lemma~\ref{curv} applies since \(2\beta-2c+1\ge0\), and the retained exponent is \(2\beta-1\). The slice integral and the single-term lower bound in Proposition~\ref{orbit} apply verbatim. The radial variable \(\sqrt{\tr X}\) has law \(\chi_{2m\beta}\), independent of the trace-normalized direction by homogeneity. Lemma~\ref{variation} with \(d=2\beta\) proves the claim. Approximation gives the full compact family, including singular members. The matrix case at integral column counts follows directly from
\(\mathcal F_{BB^*}(GG^*)=\norm{B^*G}_*\), allowing rectangular \(B\). If \(\rank B>k\), the last expression is the supremum of supports with \(k\) columns by rectangular singular value duality. It is a right-invariant seminorm.

For \(B>0\) a positive linear observation has the representation
\[
 \ip B W =\sup_{\ip{B^{-1}}A=1,\ A\succeq0}\mathcal F_A(W)^2.
\]
The upper bound follows by optimizing \eqref{varfid} on the ray through \(B\), and equality uses \(A=P(B)W/\ip BW\). Approximation handles boundary coefficients. The change-of-scale assertion follows from \eqref{varfid}.
\end{proof}

The lower limit on \(\beta\) matters. For rank two the same density calculation with \(A=e/2\), retaining the integrable power \(2\beta-2c+1>-1\), gives the tail of \(\mathcal F_A(W)^2\) proportional asymptotically to \(s^{\kappa-1}e^{-s}\), where \(\kappa=2\beta-(\delta+1)/2\). Indeed the trace-zero slice has dimension \(1+\delta\). On \(S=tA+V\) the Jacobian has degree \(4\beta-2-\delta\). On \(\norm V\le t/4\) divide by this power of \(t\) and apply dominated convergence against the transverse Gaussian. On the remaining slice the Gaussian is exponentially small and scaling \(V=tV'\) leaves a finite integral, since the determinant vanishes simply at the boundary of the trace-one ball. Conversion from \(t\) to \(s=t^2/2\) gives the asserted power. When \(c-1<\beta<c-1/2\), the matching Gamma quantile is \(s+(\beta-\kappa)\log s+O(1)\), whose ratio to \(s\) is eventually above its limit. This precludes star order.

\section{Nonconvex sublevels on Gaussian spaces}
Let \(P_i\) be finitely many orthogonal projections on a finite-dimensional real Gaussian space, and let \(\lambda_i>0\) satisfy \(\sum_i\lambda_i P_i=I\). In each range choose an isometric identification with a matrix space as above, with row dimension \(d_i\). No compatibility between these identifications is required. A section means a section parallel to that range with the orthogonal coordinate fixed.

\begin{theorem}\label{sections}
Suppose almost every section of a measurable set \(K\) in each specified range is empty or agrees up to null sets with a convex right-invariant set. If \(d=\min d_i\ge2\), then
\[
 \gamma(tK)\ge H_d\big(tH_d^{-1}(\gamma(K))\big)\qquad(t\ge1).
\]
For an orthogonal partition, a one-row cylinder in a least-dimensional block is sharp. A positive homogeneous function of degree \(h\) with such sublevels is star-smaller than \(\chi_d^h\).
\end{theorem}
\begin{proof}\atproof{psections}
Write \(I_b(v)=y g_b(y)\), \(y=F_b^{-1}(v)\) for the Gamma distribution function \(F_b\), \(b=d/2\). We have \(I_b(v)=J(v)/2\) and \(I_b''(v)=-1/g_b(y)\). The reciprocal of \(\phi''\) for \(\phi=-I_b\) is concave because \((\log g_b)'\) decreases. Thus \(\phi''(p)|z|^2\) is jointly convex, by the quadratic perspective. For the Gaussian Ornstein--Uhlenbeck semigroup \(T_s\) and \(f\) with range compactly inside \((0,1)\),
\[
 \E\phi(f)-\phi(\E f)=
 \int_0^\infty\E[\phi''(T_sf)|\nabla T_sf|^2]\,ds .
\]
Differentiate \(\E\phi(T_sf)\) and integrate by parts. Apply the identity also to averaging \(f\) over range \(P_i\). This commutes with \(T_s\) and takes the gradient to the conditional average of \((I-P_i)\nabla T_sf\). Jensen, subtraction and the resolution of identity give, for \(f=\1_K\),
\[
 I_b(\gamma K)\le\sum_i\lambda_i\,\E I_b(\Prob(K\mid(I-P_i)G)).
\]
Use \(f=\eps+(1-2\eps)\1_K\) first and take limits by continuity. The one-section theorem bounds twice each term before weighting by the derivative of the section mass under dilation. For \(d_i>d\) the same comparison holds with \(d\), since the ratio of a \(\chi_{d_i}\) density to any scaled \(\chi_d\) density is unimodal, giving star order by a single crossing of distribution functions. Differentiating Gaussian densities gives the section score \(\rank P_i-|P_iG|^2\). Their weighted sum equals the full score. Apply this argument to every dilate of \(K\), then integrate the differential inequality. Homogeneity gives the final assertion.
\end{proof}
For example one may take a union of arbitrary invariant cylinders on disjoint blocks. More generally any lower set of the block seminorms has the required sections. Right invariance alone cannot replace the section hypothesis. For two rows \(X,Y\) of real dimension \(d\) with standard Gaussian marginals and correlation \(\rho I\), \(0<\rho<1\), put \(U=\min(|X|,|Y|)\). Its quantile ratio to \(\chi_d\) tends to \(2^{-1/d}\) at zero and \(\sqrt{(1+\rho)/2}\) at one. The first follows from bounded joint density, the second by minimizing the Gaussian quadratic form over \(|X|,|Y|\ge1\), using the Gaussian radial tail for the upper estimate and small balls about parallel vectors for the lower one. For \(\rho\) near one the ratio increases between these limits. Whitening the rows preserves the common right action.

\section{The remaining angular question}
\begin{question}
For \(m>1\) and \(\Theta\) uniform on the unit sphere of \(\F^{m\times k}\), does every right-invariant seminorm satisfy
\[
             N(\Theta)^2\st\Be(d/2,(m-1)d/2)?
\]
\end{question}
The ball theorem proves this after multiplication by the independent squared radius of a uniform ball, with one added to the second beta parameter. Direct restriction to the sphere changes a convex transverse integral into a surface integral. The proof of \eqref{angle} permits cancellation after the radial average and gives no pointwise comparison of angular measures.

\end{document}